\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,newtxtext,newtxmath}
\usepackage[textwidth=154mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{microtype,fancyhdr,xcolor,graphicx}
\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{wine}{HTML}{78283A}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=wine,
pdftitle={When Matching Task Covariances Raises Test Error in Linear In-Context Learning},
pdfauthor={Samuil Petkov}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries When Matching Task Covariances Raises Test Error\\[2pt] in Linear In-Context Learning\par}
\vspace{7pt}
{\large Samuil Petkov\par}
\vspace{2pt}
{\small \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
{\small\href{mailto:samuil.petkov@ens.psl.eu}{\texttt{samuil.petkov@ens.psl.eu}}\par}
\vspace{3pt}
{\small 30 December 2026\par}
\end{center}
\begin{abstract}
In linear in-context learning, a model can have lower predicted error
when the largest test variances lie along the directions of least
training variance. We give a counterexample to the spectral ordering
conjecture of Letey and coauthors within their deterministic error
formula. For context length $\alpha d$ and $\tau d^2$ training prompts in
dimension $d\ge 2$, we determine exactly when noise can reverse the entire
ordering. With distinct training eigenvalues of mean one and
$0<\tau<1$, reversal is possible if and only if $\alpha>2$ and
$\tau<(\alpha-2)/(2\alpha-2)$. In this range every sufficiently large
noise variance works. One pair can change order at least twice as noise increases.
\end{abstract}
\noindent\textbf{MSC 2020.} 68T07, 62J05, 60B20.\quad
\textbf{Keywords.} Linear attention, task covariance, spectral bias.

\section{Two tests of the same model}

Consider a family of linear regression problems. Each task has its own
vector of regression coefficients. The covariance of those vectors
describes how much the tasks vary along different directions. We can test the model on the same distribution of
tasks, or reassign the same variances to the same directions in
reverse order. Which test gives the smaller mean squared error?

In this form of in-context learning the model receives several labelled
examples of a new task in a single prompt. It predicts the label of a new
input without updating its parameters.
Both the range of functions it can learn and the number of distinct
tasks it sees during pretraining matter for this prediction
\cite{garg,raventos}. Linear attention allows an analysis of the trained
predictor \cite{zhang} and of the joint limit of dimension, context
length and training sample size \cite{lu}.
Letey, Zavatone-Veth, Lu and Pehlevan \cite{letey} allow the covariance
of the regression coefficients to change between training and testing.
Their error formula assigns a cost to each eigenvector of the training
covariance. At fixed total test variance, moving test variance to a
direction of lower cost reduces the predicted error.

Write $d$ for the input dimension and $n$ for the number of pretraining
prompts. The parameter matrix has $d(d+1)$ entries. For
$\tau=n/d^2>1$, Letey et al.\ prove that the costs decrease as the
training eigenvalues increase. They conjecture the same ordering for
$0<\tau<1$ \cite[Appendix D, p.~30]{letey}. We show that when the
training prompts are relatively scarce and the labels sufficiently
noisy, the costs can \emph{increase} across the entire spectrum.

For example, take a training covariance $C$ with eigenvalues evenly
spaced from $1/2$ to $3/2$. Compare the two test covariances
$C$ and $2I-C$. They have the same eigenvalues in reverse order.
For contexts of length $8d$, at least $d$ available tasks,
label noise variance $3$ and $0<\tau\leq 1/16$, the second test
has smaller predicted error. The gap stays positive as $d$ grows with
$\tau$ fixed. Section~\ref{sec:finite} proves this claim.
With the same context length, the exact upper cutoff for reversing
all pairs is $\tau=3/7$ (Section~\ref{sec:cut}).

Noise can make interpolation costly in high-dimensional regression
\cite{hastie}. In kernel regression, the position of a target in the
kernel spectrum influences which components are learned first
\cite{canatar}. Related calculations study changes in the input
distribution in kernel and random-feature models \cite{ood,trip}.
Here we vary the distribution of the regression tasks and
keep the input law fixed. Nonlinear tasks change the effective
signal and noise \cite{nonlinear}.
Correlations between examples within a prompt can likewise change its
effective length \cite{sequence}. The sharp boundary of two examples
per input coordinate proved in Section~\ref{sec:context} concerns
independent examples.

\newpage
\section{The directional cost}\label{sec:cost}

A prompt comes from a task vector $w$ and consists of independent inputs
$u_i\sim N(0,I/d)$ with labels $u_i^\top w+\xi_i$, where the noises
$\xi_i\sim N(0,\rho)$ are independent of each other and of the inputs
and tasks. The pretraining pool contains $k$ independent draws from
$N(0,C)$. Each prompt uses a uniformly sampled member of this pool.
A test prompt uses a fresh draw from $N(0,T)$. Write $\ell$ for the
number of labelled examples per prompt, and set
\[
  \alpha=\ell/d,\qquad \kappa=k/d,\qquad \tau=n/d^2.
\]
We take $\alpha,\kappa>0$, $0<\tau<1$ and $\rho\geq0$. Both covariance
matrices have trace $d$. For a spectral variable $x$ we write
$\av{f(x)}=d^{-1}\sum_{i=1}^d f(x_i)$, where $x_i$ are the
eigenvalues of $C$. Thus $\av{x}=1$. The same notation applies to
integration against a bounded limiting spectral distribution of mean one.

The reduced linear attention model \cite[Eqs.~(8)--(11)]{letey} compresses
the labelled context into $d+1$ numbers. With $a_i=u_i^\top w+\xi_i$
the label of example $i$, it predicts the response at $u$ by
\[
 \widehat a=u^\top\Gamma
 \begin{pmatrix}
  (d/\ell)\sum_{i=1}^{\ell}a_i u_i\\
  \ell^{-1}\sum_{i=1}^{\ell}a_i^2
 \end{pmatrix}.
\]
Thus $\Gamma$ learns how to use the empirical input--label correlations
and the mean squared label. Among least-squares fits on the training
prompts, choose the matrix $\Gamma$ of smallest Frobenius norm. This is
the limit of ridge regression as the penalty goes to zero.

The ordering theorems below concern the
\emph{deterministic error formula}. Transferring an error comparison to
a random trained predictor uses the high-dimensional approximation
of \cite[Appendices B and C]{letey}. We do not prove a finite-sample
error bound for the predictor.

The result of fitting the model enters the calculation through two
positive numbers. One accounts for using a finite task pool, the other
for fitting a finite number of prompts. In the notation of
\cite[Eqs.~(16)--(22), (C.7)--(C.8)]{letey},
write $t$ for the effective ridge $\widetilde\lambda$ and
$\delta=(1+\rho)/\alpha$ for the noise due to finite context.
The effective noise is $\sigma=t+\delta$.
The number $A$ rescales the training variances to account for the finite
task pool. The function $F$ describes the inverse of the resulting
shifted covariance along each eigenvector. The scalar $A$ and the
normalized trace $M$ satisfy
\begin{equation}\label{eq:fixed}
 F(x)=\frac{1}{Ax+\sigma},\qquad M=\av{F(x)},\qquad
 A=1-\frac{1-\sigma M}{\kappa},\qquad tM=1-\tau .
\end{equation}
The derivative $F'$ is taken with respect to $\sigma$ at fixed spectrum
and $\kappa$, including the variation of $A$ through the first three
relations. The last relation selects the value of $\sigma$ at which
we evaluate the derivative. In particular $A'=(M+\sigma M')/\kappa$,
as in \cite[Eq.~(D.2)]{letey}. This follows by the product rule from
\eqref{eq:fixed}. The factor $\sigma$ multiplying $M'$ is absent in
the expanded derivative in their Eq.~(C.2). Define
\begin{equation}\label{eq:q}
 q=\frac{\rho+\sigma-\sigma^2 M-t(1-2\sigma M-\sigma^2 M')}
 {\tau-(1-2tM-t^2 M')},\qquad
 K(x)=qF(x)+(qt-\sigma^2)F'(x).
\end{equation}
The cost $K$ matters because the dependence of the predicted test error on
the task covariance takes a simple form. With test context length and
noise fixed, Eqs.~(C.7)--(C.10) of \cite{letey} give one term depending
only on the trace of $T$, and a second term $d^{-1}\tr[T K(C)]$.
For two test covariances of equal trace the first term cancels, leaving
\begin{equation}\label{eq:risk}
 \mathcal E(T_1)-\mathcal E(T_2)
 =\frac{1}{d}\tr\big[(T_1-T_2)K(C)\big].
\end{equation}
Here $K(C)$ assigns $K(x_i)$ to the corresponding eigenvector of $C$.
If the test covariance is diagonal in this basis, each term in the trace
is a test variance multiplied by the corresponding cost. Letey et al.\ call $d^{-1}\tr[T K(C)]$ the
misalignment. Our question is which orientation of $T$ minimizes
that quantity at fixed eigenvalues. The conjectured ordering is $K(x)\le K(z)$ for each pair of
training eigenvalues $x>z$.

\newpage
\section{A quadratic in the fraction of variance retained}

The quantity $y_x=Ax/(Ax+\sigma)$ is the fraction of the spectral
component at $x$ retained after shrinkage. To separate the dependence
on $x$ from the dependence on the whole spectrum, let
\[
 s=\sigma/A,\qquad y_x=\frac{x}{x+s},\qquad
 h=\av{y_x},\qquad \theta=\av{y_x(1-y_x)} .
\]
Then $A=1-h/\kappa$. Two more ratios measure respectively the
contribution of the effective ridge to the noise and the sensitivity
of $s$ to $\sigma$. We write
\begin{equation}\label{eq:params}
 v=\frac{t}{\sigma}=1-\varepsilon,\qquad
 \varepsilon=\frac{\delta}{\sigma},\qquad
 b=\frac{\kappa-h}{\kappa-h+\theta}.
\end{equation}

\begin{lemma}\label{lem:quad}
Equations~\eqref{eq:fixed} have a unique solution with $A,t>0$.
With
\begin{equation}\label{eq:R}
 R=\frac{\rho+\delta(2h-1)}{\delta(1-h)+t b\theta},
\end{equation}
the cost satisfies
\begin{equation}\label{eq:quad}
 vK(x)=(1-y_x)(1+\varepsilon R+vbR y_x).
\end{equation}
\end{lemma}

\begin{proof}
Regard $h$ as a function of $s>0$. Since $s h'(s)=-\theta$, the
function $\sigma(s)=s(1-h/\kappa)$ has derivative
$A+\theta/\kappa>0$ on the interval $h<\kappa$. It ranges from zero
to infinity there. On the subinterval $\sigma>\delta$, the product
$(1-\delta/\sigma)(1-h)$ increases strictly from zero to one.
This product is $tM$, so it equals $1-\tau$ at a unique point.

Differentiation gives $d\log s/d\log\sigma=b$. Using
$\sigma F(x)=1-y_x$ and differentiating both sides gives
\[
 -\sigma^2F'(x)=(1-y_x)(1-by_x),\qquad
 -\sigma^2M'=1-h-b\theta .
\]
The numerator and denominator of $q$ in \eqref{eq:q} are therefore
\[
 N=\rho+\delta h+t b\theta,\qquad
 D=v\big[\varepsilon(1-h)+v b\theta\big]>0.
\]
Thus $R=vq/\sigma-1$ and $R>-1$. Substituting for $F$ and $F'$ in
\eqref{eq:q} proves \eqref{eq:quad}.
\end{proof}

For two distinct eigenvalues, subtracting \eqref{eq:quad} gives
\begin{equation}\label{eq:pair}
 \frac{v[K(x)-K(z)]}{y_x-y_z}
 = R\big[vb(1-y_x-y_z)-\varepsilon\big]-1 .
\end{equation}
If $R\le 0$, the bracket is at least $-1$ and $R>-1$, so the
right-hand side is strictly negative. If $R>0$, it decreases with
$y_x+y_z$. Thus checking the two smallest distinct eigenvalues is
enough to decide whether the conjectured ordering holds on the whole
spectrum. Checking the two largest distinct eigenvalues decides
whether every pair has the opposite strict ordering.

\section{Reversal at finite ratios}\label{sec:finite}

\begin{theorem}\label{th:finite}
Suppose $\av{x}=1$, $0\le x\le2$ and
\[
  \rho=3,\qquad \alpha=8,\qquad \kappa\ge1,\qquad 0<\tau\le1/16 .
\]
Then for every $2\ge x>z\ge0$,
\begin{equation}\label{eq:reverse}
 v[K(x)-K(z)]\ge\frac{7}{120}(y_x-y_z)>0 .
\end{equation}
\end{theorem}
\begin{proof}
Here $\delta=1/2$. Equation~\eqref{eq:fixed} gives
\[
 \tau=h+\varepsilon(1-h)\ge h
 \ge \left\langle \frac{x}{s+2}\right\rangle =\frac{1}{s+2}.
\]
It follows that $s\ge14$ and $0\le y_x\le1/8$.
Since $\theta\le h$ and $\kappa\ge1$, both $b$ and $A$ are at
least $1-h\ge15/16$. In particular $\sigma=As\ge105/8$, so
$\varepsilon\le4/105<1/25$ and $v\ge24/25$.
Using $t b\theta\le s h\le\av{x}=1$ in \eqref{eq:R} yields
\[
 R\ge \frac{3-1/2}{1/2+1}=\frac53.
\]
The right-hand side of \eqref{eq:pair} is thus bounded below by
\[
 \frac53\left(\frac{24}{25}\frac{15}{16}\frac34-\frac1{25}\right)-1
 =\frac7{120}.
\]
\end{proof}

\begin{corollary}\label{cor:gap}
Under the assumptions of Theorem~\ref{th:finite}, the predicted
error on fresh tasks drawn from $N(0,C)$ exceeds that on the reflected
covariance whenever the spectrum is nonconstant. More precisely,
\begin{equation}\label{eq:gap}
 \mathcal E(C)-\mathcal E(2I-C)\ge
 \frac{343}{5888}\,\tau\,\Var(x),\qquad \Var(x)=\av{(x-1)^2}.
\end{equation}
\end{corollary}
\begin{proof}
Both test covariances are positive semidefinite with trace $d$.
By \eqref{eq:risk} the difference is $2\Cov(x,K(x))$. To bound it,
use $\tau\le h+\varepsilon\le (1+8/15)/s$ and $s\ge14$ to obtain
\[
 \frac{y_x-y_z}{x-z}=\frac{1/s}{(1+x/s)(1+z/s)}
 \ge\frac{15\tau}{23}\frac{49}{64}.
\]
For independent draws $x,z$ from the spectral distribution,
$2\Cov(x,K(x))$ is the expectation of $(x-z)(K(x)-K(z))$.
Apply \eqref{eq:reverse}, use $v\le1$, and observe that the
expectation of $(x-z)^2$ is $2\Var(x)$.
\end{proof}

For the example in the introduction, take
\[
 x_i=\frac12+\frac{i-1/2}{d},\qquad i=1,\ldots,d.
\]
The eigenvalues are positive and distinct, $2-x_i=x_{d+1-i}$ and
$\Var(x)=(1-d^{-2})/12$. The lower bound in \eqref{eq:gap} therefore
is at least $343\,\tau/94208$ in every dimension $d\ge2$.
The two tests thus differ even in the proportional limit. Appendix~\ref{app:test}
compares them on trained predictors.

\section{Where the ordering changes}\label{sec:small}

The finite example uses a high noise level. In this section we first
take the deterministic formula as given and then decrease $\tau$.
We need no estimate that is uniform in $d$ for the convergence of a
random predictor. The same calculation gives
the leading threshold in noise when the number of training prompts is
small relative to the parameter count.

\begin{theorem}\label{th:small}
Fix $\kappa,\alpha>0$, $\rho\ge0$ and a spectral distribution of mean
one supported in $[0,L]$. As $\tau\downarrow0$, uniformly for distinct
$x,z$ in $[0,L]$,
\begin{equation}\label{eq:first}
 \frac{K(x)-K(z)}{x-z}
 =\frac{\rho-1-2\delta}{(1+\delta)^2}\,\tau+O(\tau^2).
\end{equation}
Hence for $\alpha>2$ the ordering reverses at sufficiently small $\tau$
if $\rho>\rho_c=(\alpha+2)/(\alpha-2)$, and the conjectured ordering
holds at sufficiently small $\tau$ if $\rho<\rho_c$. For
$\alpha\le2$ the latter conclusion holds for every fixed $\rho$.
\end{theorem}

\begin{proof}
Put $u=1/s$. Since $\tau\ge h\ge1/(s+L)$, $u\to0$.
Then $h=u+O(u^2)$, $\theta=u+O(u^2)$, $A,b=1+O(u)$ and
$\varepsilon=\delta u+O(u^2)$. Consequently
\[
 \tau=(1+\delta)u+O(u^2),\qquad
 R=\frac{\rho-\delta}{1+\delta}+O(u).
\]
Use \eqref{eq:pair} and $(y_x-y_z)/(x-z)=u/[(1+ux)(1+uz)]$.
In particular the error bound does not deteriorate for small
eigenvalue spacings.
\end{proof}

To resolve the splitting near $\rho_c$, take $\alpha>2$, write
$\delta_c=2/(\alpha-2)$ and set
\[
 x_*=\frac{\av{x^2}+(1-\delta_c)(\delta_c+1/(2\kappa))}{1+\delta_c}.
\]
For each fixed pair $x\ne z$, its unique local crossing near $\rho_c$
is
\begin{equation}\label{eq:critical}
 \rho_{xz}(\tau)=\rho_c+\frac{x+z-2x_*}{1-2/\alpha}\,\tau+O(\tau^2).
\end{equation}
Indeed, for $m_2=\av{x^2}$, bounded support gives the convergent
expansions $h=u-m_2u^2+O(u^3)$ and $\theta=u-2m_2u^2+O(u^3)$.
Thus $b=1-u/\kappa+O(u^2)$ and
\[
 \delta(1-h)+t b\theta
 =1+\delta-2(m_2+\delta+1/\kappa)u+O(u^2).
\]
At $\rho=\rho_c$, the numerator of $R$ is
$1+\delta_c+2\delta_c u+O(u^2)$. Substitution in \eqref{eq:pair}
gives $(2x_*-x-z)u+O(u^2)$ for its right-hand side.
At $u=0$ the same expression is $(\rho-1-2\delta)/(1+\delta)$,
with derivative $(1-2/\alpha)/(1+\delta_c)$ at $\rho_c$.
Since $\partial_u\tau=1+\delta_c$ there, the analytic implicit
function theorem first gives $u$ as a function of $\tau,\rho$ and
then yields \eqref{eq:critical}.

The leading threshold depends only on noise and context length.
The second spectral moment and the size of the task pool enter the
correction in \eqref{eq:critical}.

\paragraph{An intermediate ordering.}
At $\alpha=6$ and $\kappa=1$, take equally weighted eigenvalues
$1/2,1,3/2$. For $\rho=2$ choose $s=24$ in the scalar equations.
Then $\tau=h+\delta/s=60553/999600$. Direct substitution in
\eqref{eq:quad} gives
\[
 393<10^6[K(1)-K(1/2)]<394,\qquad
 -445<10^6[K(3/2)-K(1)]<-444.
\]
The most costly direction is the one with intermediate training
variance. Figure~\ref{fig:cross} keeps the training ratio fixed while
varying the noise. At $\rho=2$ the signs are exact.

\begin{figure}[!ht]
\vspace{-6pt}
\centering
\includegraphics[width=.85\linewidth]{crossings.pdf}
\caption{The differences for adjacent pairs have opposite signs in the
shaded interval. The zeros near $1.954$ and $2.057$ are numerical
solutions of \eqref{eq:fixed} and \eqref{eq:pair}.}
\label{fig:cross}
\end{figure}

\clearpage
\section{A sharp condition on context length}\label{sec:context}

The expansion in Theorem~\ref{th:small} describes small $\tau$.
For short contexts one can exclude reversal on the entire interval
$0<\tau<1$.

\begin{theorem}\label{th:context}
Fix $\kappa>0$ and a bounded, nonconstant training spectrum of mean one.
If $0<\alpha\le2$, then $K(x)<K(z)$ for every pair $x>z$ in the
spectrum, every noise variance $\rho\ge0$ and every $0<\tau<1$.
If $\alpha>2$, there are choices of $\rho$ and $\tau$ for which
$K(x)>K(z)$ for every such pair.
\end{theorem}

\begin{proof}
Suppose $\alpha\le2$. Then $\delta\ge(1+\rho)/2$. By
\eqref{eq:pair}, the ordering holds strictly if $R\le0$. When $R>0$,
the right-hand side of \eqref{eq:pair} is at most
$(vb-\varepsilon)R-1$. This is negative for $\varepsilon\ge1/2$
because $b\le1$ and $v=1-\varepsilon$.

It remains to consider $R>0$ and $\varepsilon<1/2$.
Put $w=\sigma h$ and $D_*=\delta(1-h)+t b\theta>0$.
Cauchy--Schwarz and $\av{x}=1$ give
\[
 h^2=\left\langle \sqrt{x}\,\frac{\sqrt{x}}{x+s}\right\rangle^2
 \le \av{x}\left\langle\frac{x}{(x+s)^2}\right\rangle
 =\frac{\theta}{s}.
\]
Since $\theta\le h$, we have $b\ge(\kappa-h)/\kappa=A$.
Consequently $t b\theta\ge v\sigma A s h^2=v w^2$.
Use $vb-\varepsilon\le1-2\varepsilon$ and
$\rho\le2\delta-1$ in \eqref{eq:R} to obtain
\begin{align*}
 D_*\big[(vb-\varepsilon)R-1\big]
 &\le (1-2\varepsilon)(\delta-1+2\delta h)
      -\delta(1-h)-v w^2\\
 &= -1+2\varepsilon(1-\delta)
      +(3-4\varepsilon)\varepsilon w-v w^2\\
 &\le -1+\varepsilon+v(3\varepsilon w-w^2)
 \le -1+\varepsilon+\tfrac94 v\varepsilon^2 .
\end{align*}
Here we used $\delta\ge1/2$, $\delta h=\varepsilon w$ and
$3-4\varepsilon\le3v$. The last bound is negative because
$v\varepsilon^2=\varepsilon(1-\varepsilon)\varepsilon\le1/8$.
This proves the first assertion.

If $\alpha>2$, choose any fixed $\rho>(\alpha+2)/(\alpha-2)$.
The leading coefficient in \eqref{eq:first} is then positive.
The uniform error bound gives a common interval of positive $\tau$
on which every distinct pair reverses.
\end{proof}

\newpage
\section{How many training prompts allow a complete reversal?}\label{sec:cut}

Suppose the number of examples in a prompt and the size of the
pretraining set are both fixed. Can increasing the label noise alone
reverse the ordering of \emph{every} pair? For a covariance with distinct
eigenvalues, there is an exact answer.

\begin{theorem}\label{th:fixed}
Let the $d\times d$ training covariance have $d\ge2$ distinct eigenvalues
of mean one. Fix $\alpha,\kappa>0$ and $0<\tau<1$. There exists a noise
variance $\rho\ge0$ for which $K(x)>K(z)$ whenever $x>z$ in the
spectrum if and only if
\begin{equation}\label{eq:cut}
  \alpha>2\qquad\text{and}\qquad
  \tau<\tau_*(\alpha):=\frac{\alpha-2}{2(\alpha-1)} .
\end{equation}
When \eqref{eq:cut} holds, every sufficiently large $\rho$ works.
Otherwise the two largest eigenvalues $x>z$ satisfy $K(x)<K(z)$
at every finite $\rho\ge0$.
\end{theorem}

For example, at context length $8d$ the cutoff is $3/7$. Changing
the number of tasks in the training pool can change how much noise
is needed. It has no effect on the cutoff.

\begin{proof}
First let $\rho$ tend to infinity. Since $s\ge\sigma>\delta=(1+\rho)/\alpha$,
we have $y_x\to0$ uniformly on the spectrum. Hence $h,\theta\to0$
and $b\to1$. From $1-\tau=(1-\varepsilon)(1-h)$ we obtain
$\varepsilon\to\tau$. Dividing the numerator and denominator of
\eqref{eq:R} by $\delta$ now gives $R\to\alpha-1$, since
$t/\delta\to(1-\tau)/\tau$. Thus uniformly over distinct pairs,
\[
  \frac{v[K(x)-K(z)]}{y_x-y_z}\longrightarrow
       (1-2\tau)(\alpha-1)-1 .
\]
This limit is positive precisely under \eqref{eq:cut}.

For the converse take the two largest eigenvalues $x>z$ and set
$Y=y_x+y_z$ and $B=vb(1-Y)-\varepsilon$.
Only the largest eigenvalue lies above $z$, with weight $1/d\le1/2$.
Consequently
\[
  2h\le Y,\qquad
  \theta=\av{y(1-y)}\ge h(1-Y).
\]
Here $y$ denotes the variable $y_x$ under the spectral average.
We may suppose $R>0$ and $B>0$, since otherwise the right-hand side of
\eqref{eq:pair} is negative. Then $Y<1$ and
\[
 B\le v(1-2h)-\varepsilon=1-2\tau.
\]
In particular $\varepsilon\le\tau<1/2$.
As $\sigma h\le sh\le\av{x}=1$, we have $2\delta h\le2\varepsilon<1$.
Hence the numerator of $R$ is strictly less than $(\alpha-1)\delta$.
The denominator is at least $\delta$, since
\[
 tb\theta\ge\sigma vb h(1-Y)\ge\sigma\varepsilon h=\delta h .
\]
Thus $0<R<\alpha-1$ and $BR<(1-2\tau)(\alpha-1)$.
If \eqref{eq:cut} fails, then $BR<1$, even at equality in the
cutoff. Equation~\eqref{eq:pair} finishes the proof.
\end{proof}

\newpage
\subsection{Two limits of the criterion}

In the proof, the two largest eigenvalues control the most difficult
pair to reverse. A smaller pair can behave quite differently. Fix
$\alpha=80$, $\kappa=1$ and $\tau=9/16$. The sample ratio is above
$\tau_*(80)=39/79$. Consider the four training eigenvalues
\[
  \frac29,\qquad\frac23,\qquad\frac{10}{9},\qquad 2 .
\]
At $\rho=2/3$ the scale is $s=2/3$. Substituting into
\eqref{eq:fixed} and \eqref{eq:q} gives
\[
 K(2/3)-K(2/9)=\frac{41}{840},\qquad
 K(2)-K(10/9)=-\frac{157}{240}.
\]
Thus the bottom pair reverses while the top pair retains the conjectured
order. Moreover, increasing the noise further eventually restores the
order of the bottom pair as well. The limit in the proof of Theorem~\ref{th:fixed} is strictly negative.
Already at $s=2$, which corresponds to $\rho=285/7$, direct
substitution gives $K(2/3)-K(2/9)<0$.

In fact the bottom pair must change order at least twice as $\rho$
increases from zero. At $\rho=0$, if $R>0$ then
\[
 R\le \frac{2h-1}{1-h}\le\frac{2\tau-1}{1-\tau}=\frac27 .
\]
The bracket in \eqref{eq:pair} is at most one, so the bottom gap is
negative. The same holds for $R\le0$. The solution $s$ varies
continuously with $\rho$ by the strict monotonicity in the proof of
Lemma~\ref{lem:quad}. The gap therefore has at least two zeros, with
$0<\rho_1<2/3<\rho_2<285/7$.

The weight at the top also matters. Keep the same $\alpha,\kappa,\tau$
but replace the four eigenvalues by
\[
  \frac19,\qquad\frac{35}{27},\qquad\frac{35}{27},\qquad\frac{35}{27}.
\]
The mean is still one. At $\rho=26/9$ the scale is $s=7/9$ and
\[
 K(35/27)-K(1/9)=\frac{96}{833}>0 .
\]
There are only two distinct values, so this reverses the whole
ordering above the cutoff. The upper value has weight $3/4$, and
the inequality $2h\le Y$ fails. More generally the proof of
Theorem~\ref{th:fixed} works for a finite distribution on at least two
points whenever the mass at its largest point is at most $1/2$.

\paragraph{Formal and numerical checks.}
The Lean proofs start from the deterministic cost in \eqref{eq:q}.
They cover bounded training spectra in Sections~\ref{sec:finite}--\ref{sec:context},
including the local expansion \eqref{eq:critical} for each fixed pair.
For simple empirical spectra they give the equivalence in
Theorem~\ref{th:fixed}. Lean also checks the extension to a weighted spectrum and
the two distinct zeros in the example above. An independent calculation
using rational arithmetic differentiates \eqref{eq:fixed} directly.
The curves and training experiment are numerical and outside Lean.

\paragraph{Lean proofs and examples.} \href{https://github.com/SamPetkov/linear-icl-ordering}{\texttt{github.com/SamPetkov/linear-icl-ordering}}.

\paragraph{AI assistance.}
AI systems contributed to the mathematical arguments, Lean proofs,
literature search, numerical checks and writing of this paper.

\newpage
\appendix
\section{A check with trained predictors}\label{app:test}

How large must the dimension be before the sign in Corollary~\ref{cor:gap}
is visible in training runs? We use its midpoint grid and take
$k=d$, $\ell=8d$ and $n=d^2/16$. For each run we draw a new task pool
and new training prompts, then fit the minimum-norm matrix $\Gamma$
of Section~\ref{sec:cost}. We compare the two test distributions on
\emph{the same fitted predictor}. The only randomness left in the
reported gap comes from training.

\begin{center}
\includegraphics[width=.98\linewidth]{finite-size.pdf}
\end{center}
\begingroup\small\noindent
\textbf{Figure 2.} Mean test error on $C$ minus mean test error on $2I-C$.
Points show averages over $2048,1024,512,256,128$ independent fits,
respectively. Bars are approximate pointwise 95\% Student intervals for the means.
Dashed curves give \eqref{eq:risk} evaluated on the corresponding finite
spectra. The vertical scale is multiplied by $1000$.\par\endgroup

\paragraph{Averaging over the test prompt.}
We can integrate out the test examples exactly. Write $\Gamma=(G,g)$,
where $G$ consists of the first $d$ columns. Set
$z=(d/\ell)\sum_i a_i u_i$ and $r=\ell^{-1}\sum_i a_i^2$.
For a fresh task $w\sim N(0,T)$, Gaussian fourth moments give
\[
 \mathbb E[zw^\top]=T,\qquad
 \mathbb E[zz^\top]=(1+1/\ell)T+\delta I.
\]
Indeed, conditional on $w$, each $d a_i u_i$ has mean $w$ and
covariance $ww^\top+(\lVert w\rVert^2+d\rho)I$.
The mixed terms with $r$ vanish by simultaneous sign reversal of
the task and the label noises. The law of $r$ depends only on the
spectrum of $T$, which is the same in both tests. Averaging the squared
prediction error over the query and subtracting therefore gives
\[
 \mathcal E_\Gamma(C)-\mathcal E_\Gamma(2I-C)
 =\frac{2}{d}\tr\!\left[(C-I)
 \left((1+1/\ell)G^\top G-G-G^\top\right)\right].
\]

\paragraph{Generating training prompts.}
For each task in a prompt, set $S=\lVert w\rVert^2/d+\rho$ and draw
$a\sim\chi_\ell^2/\ell$. Gaussian conditioning on the labels gives
\[
 r=Sa,\qquad z\mid w,a\sim N\!\left(aw,
 \frac{dSa}{\ell}\left(I-\frac{ww^\top}{dS}\right)\right).
\]
We use this law to avoid storing the inputs. As a check at $d=16$ we
also generated all inputs in 512 additional fits per noise level.

\paragraph{Size of the effect.}
For $\rho=3$, $d=32$ is the first size tested at which the interval
excludes zero. The predicted gap lies above the intervals through
$d=96$. At $d=128$ the
mean gap is $0.00453$ with interval $[0.00388,0.00518]$, against
a prediction of $0.00430$. The reflected test gives lower error in
115 of 128 fits. With noiseless labels the gap is negative in all
128 fits. The experiment concerns one training ratio and one family
of spectra. It illustrates the reversal without estimating the
cutoff in Theorem~\ref{th:fixed}.
\end{document}